\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite-fold representations with one algebraic coordinate of degree nine},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Finite-fold representations with one\\algebraic coordinate of degree nine}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft 119A, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a fixed computable real algebraic field such
that every computably enumerable set has a finite-fold
representation with two ordinary integer unknowns and
one algebraic integer in that field.
At every solution the last coordinate has degree exactly
nine, and its minimal polynomial has just one real root.
Two sextic norms and a bound for the input labels reduce
the control of integral lifts to triples of conjugates
on curves of genera four and seven.
Ramification forces the two cubic radicals to enter the
tower at different steps, and their weighted sum generates
the full degree-nine extension.
The representing polynomial has degree ninety in the
unknowns, also with three or four ordinary coordinates.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The number of unknowns depends on where the witnesses may
lie. Sun and Xie~\cite[Theorem~1.1]{SX} give representations
with five ordinary integers, or with three integers and
one nonnegative integer. Shlapentokh~\cite{Sh103} studied
Diophantine definitions in extensions of totally real fields.
Ganz~\cite[Theorem~5.2(3)]{Ganz103} constructs a computable
algebraic field with decidable root set and a complete
problem for systems of quadratics in three variables.
Here we study the actual set of solutions to one equation
in a ring of algebraic integers. We do not resolve the
three- or four-variable problem over \(\Z\).

\begin{definition}
Fix a computable enumeration of programs and write \(W_j(e)\)
for the set of distinct nonnegative integers printed by program
\(j\) on input \(e\). Repetitions are ignored and
\(\mathbb N\) includes zero. Work in a fixed computable
algebraic closure of \(\Q\). A field has \emph{effective
Northcott} if one can list all its elements up to any given
rational bound on absolute multiplicative Weil height \(H\).
\end{definition}

\subsection{One algebraic coordinate}

Write \(L_0=L\cap\mathbb R\) in the chosen embedding of
the tower below. To state the conclusion without reference
to any program, put
\[
 \mathcal D_9=\{\alpha\in\mathcal O_{L_0}:
                  [\Q(\alpha):\Q]=9\}.
\]
This is one decidable set of algebraic integers independent
of the input and of the represented set. Membership always
includes the fixed field condition.

\begin{restated}{cor:one119}
For \(r=3,4,5\) every computably enumerable set of
nonnegative integers is represented by an integer
polynomial of degree ninety in the unknowns on
\(\Z^{r-1}\times\mathcal D_9\), with only finitely many
solutions at each input. Enlarging the last domain to
\(\mathcal O_{L_0}\) adds no solutions. The minimal
polynomial of the last coordinate has just one real root.
\end{restated}

In particular the solubility problem on each of these
fixed mixed domains is undecidable. The
field restriction is part of the assertion. The
real root of the specialised polynomial in the last
variable exists at every ordinary integer tuple, but
need not belong to the selected field.

\subsection{The tower theorem}

The construction distinguishes two choices of parameters
in \cite[Sections 619 and 620]{Comp119}. The direct
polynomials there have degrees 94 and 148 in three and
four variables over a totally real field. The construction
with a computably selected prime permits a Galois tower
but requires choosing the prime separately at each input.
Here the tower contains a primitive cube root of unity.
The coefficients for a fixed number field, denominator set
and arity are computed once, before the two input integers
are supplied. Shanks' cyclic cubic fields and Hoshi's
classification~\cite{Shanks118,Hoshi118} separate the
inputs. The effective superelliptic bound of B\'erczes,
Evertse and Gy\H{o}ry~\cite{BEG} enumerates the points to
protect at each finite stage.

In what follows \(\mathcal O_{K,S}\) denotes the union
of the rings of integers with denominators allowed at
all places above \(S\) in finite layers containing \(E\).
\begin{restated}{th:field119}

There is one computable Galois extension \(L/\Q\), with
group
\[
             \left(\prod_{\mathbb N} C_3\right)\rtimes C_2
\]
where \(C_2\) acts by inversion, having the following
properties. For every number field \(E\) put \(K=EL\). Let \(S\) be any
finite set of finite places of \(E\).
Put \(L_0=L\cap\mathbb R\) in our chosen embedding.
The field \(K\) has effective Northcott, and membership
in \(K\) and in \(\mathcal O_{K,S}\) is decidable.
For every \(r\ge3\) there is an effective integer polynomial
in \(j,e\) and \(r\) unknowns, depending on \(E,S,r\),
such that simultaneously for
\[
                   \mathcal O_{L_0}\subseteq R\subseteq\mathcal O_{K,S}
\]
its \(R\)-points at ordinary \(j,e\in\mathbb N\) partition
into nonempty finite sets indexed by the distinct outputs
of \(W_j(e)\). Given an output, its whole set of points
can be computed for \(R=\mathcal O_{K,S}\) and for any
such \(R\) with decidable membership.
In particular each computably enumerable subset of
\(\mathbb N\) has a representation with finite fibres.

The fibres are geometrically integral, smooth at every
\(R\)-point and have smooth real and \(p\)-adic points
with coordinates in \(\Z_p\) at every finite prime \(p\).
They have no ordinary integral point. The total degree
in the unknowns is \(90\cdot5^{\max(0,r-5)}\), in particular
\(90\) for each of three, four and five.
\end{restated}

\begin{figure}[ht]
\centering
\(\begin{tikzcd}
 (x,\eta,y)\arrow[r,mapsto]\arrow[d,mapsto]&
     (T,Z)\arrow[d,mapsto]\\
 H_c\arrow[r,mapsto]&T=N^3H_c
\end{tikzcd}\)
\caption{A single test maps to a fixed superelliptic curve.
Over a previously occurring point, the lower row leaves
a finite list of labels and sextic fibres. The case where
only the coordinate \(T\) lies in the previous field is
handled by local ramification.}
\end{figure}
\section{Triples of conjugates and heights}

We first isolate the finiteness input. It guarantees that
a search by rejection terminates. No bound on the number
of rejections will be needed.

\begin{lemma}\label{lem:triples117f}
Let \(C\) be a smooth projective geometrically integral
curve of genus at least four over a number field \(B\).
Fix an affine open with affine coordinates and let \(S\)
be a finite set of finite places of \(B\). Only
finitely many \(S\)-integral points of degree three over \(B\)
have a sum \(D\) of their three conjugates with
\(h^0(C_{\overline B},\mathcal O(D))=1\).
\end{lemma}
\begin{proof}
Pass to a fixed finite extension if needed to translate
\(\operatorname{Pic}^3 C\) to the Jacobian \(J\), keeping
the same triples of \(B\)-conjugates. Write
\(\pi:C^{(3)}\to W_3\subset J\) for the Abel map.
On the locus in question the complete linear system
consists of just \(D\), so the fibre is a point.
For a reduced divisor \(P_1+P_2+P_3\), the image of
the differential is spanned by the three evaluations
of regular differentials at the \(P_i\), viewed as
vectors in \(T_0J=H^0(C,\Omega^1)^*\) after choices
of local parameters. This follows by differentiating
the three Abel integrals separately over \(\mathbb C\).
The vectors are independent here by Riemann--Roch.

By Faltings' Mordell--Lang theorem~\cite{Faltings101}
the closure of the images of our triples is a finite
union of translates of abelian subvarieties. Work with
an irreducible component \(A+c\) of positive dimension
\(r\). It is covered densely by the indicated images.
Above its general point the fibre is a single reduced
triple with \(h^0=1\), since the complementary conditions
are closed under the proper Abel map. There is consequently
a unique dominating component of its inverse image and
a rational inverse there, by generic degree one in
characteristic zero.

Suppose \(r\ge2\). Since \(r\le3<\dim J\), the annihilator
\(V\) of \(T_0A\) in \(H^0(C,\Omega^1)\) is nonzero.
The case
\(r=3\) is impossible: then \(W_3=A+c\), whereas differences
of elements of \(W_3\) contain \(C-C\), which generates
\(J\). Thus \(r=2\) and \(\dim V\ge2\).
The differential of the rational inverse at general points
shows that \(T_0A\) lies in the span of the three evaluations.
Their restrictions to \(V\) therefore span at most a line.
The linear system \(V\), after removal of its fixed divisor,
defines a nonconstant map from \(C\) to a projective space.
Except for the finitely many base points, the three points
must all have the same image. Such triples form a family
of dimension at most one because the map has finite fibres.
Allowing some members of the triple to be fixed base points
does not increase this bound. This contradicts \(r=2\).

For \(r=1\) use the rational inverse to pull symmetric
polynomials in the affine coordinates back to the elliptic
translate. Some such polynomial with rational coefficients
is nonconstant there. Indeed the coefficients of the product
of the three linear polynomials
\(V_0+\sum_{\nu}V_\nu x_\nu(P_i)\) in independent variables
\(V_\nu\) determine the unordered triple by factorisation.
At the indicated triples these coefficients are integral outside the places above \(S\).
Pass to a number field defining the translate and the
rational inverse. A nonconstant coefficient is a rational
function on a smooth projective curve of genus one and has
a pole. Siegel's theorem~\cite[\S1]{ABP} gives only finitely
many points with \(S\)-integral value outside its poles. For
clarity, the function defines a finite morphism to the
projective line. The coordinate ring above the affine
line is finite over the polynomial ring in this function,
so integral values give integral affine coordinates after
inverting a fixed finite set of primes. This justifies
the application of Siegel's theorem. The finitely many
points excluded from the rational inverse add only finitely
many triples with \(h^0=1\). This excludes all positive
dimensional components and proves the lemma.
\end{proof}

\subsection{Excluding new elements of small height}

Let \(F/D\) be a finite Galois extension of number fields
with group \(S_3\) or \(C_3\). Suppose the rational prime
\(q_n\) is unramified in \(D\) and at every place above it
the relative inertia group is generated by a transposition
in the first case and is the full group in the second.
For \(\alpha\in F\setminus D\) put \(d=[D(\alpha):D]\).
We claim
\begin{equation}\label{eq:height116}
                 q_n\le 2^{d(d-1)} H(\alpha)^{2d(d-1)},
                      \qquad 2\le d\le6 ,
\end{equation}
where \(H\) is absolute multiplicative height.
At each such place the conjugates of inertia generate
the full group. Inertia cannot act trivially on all
embeddings of the nontrivial intermediate field
\(D(\alpha)\) over \(D\), as the kernel of this action
is normal. Thus every such place
divides the relative discriminant, whose absolute norm is
at least \(q_n^{[D:\Q]}\).

For completeness put \(T=D(\alpha)\) and let \(\mathfrak b\)
be the denominator ideal of \(\alpha\) there. The lattice
generated over \(\mathcal O_D\) by \(1,\alpha,\ldots,\alpha^{d-1}\)
lies in \(\mathfrak b^{-(d-1)}\). Comparing local determinants
bounds the norm of the relative discriminant of \(T/D\)
by the absolute norm of the discriminant of this power basis
times \((\mathrm N\mathfrak b)^{2(d-1)}\).
For conjugates \(x,y\) at any embedding use
\(|x-y|\le2\max(1,|x|)\max(1,|y|)\) in the Vandermonde product.
The resulting archimedean factors and the denominator norm
give the right side of \eqref{eq:height116} raised to
\([D:\Q]\). This proves the bound.

In a fixed number field the height search is effective.
An element of degree \(k\) with height at most \(B\)
has primitive minimal polynomial with coefficients bounded
by \(2^k B^k\), by expanding the product of linear factors
and using the definition of height. Enumerate up to the
degree of the field, test membership by number field
arithmetic and compare heights as real algebraic numbers.
An upper bound for the height of a proposed element can
likewise be computed from its minimal polynomial.
\section[Direct parameters in a Galois extension]{Direct polynomial inputs in three, four and five integral unknowns}
\label{sec:field119}

We take cyclic steps over \(F=\Q(\sqrt{-3})\). Complex
conjugation then acts by inversion, leaving no cyclic cubic
quotient over \(\Q\). The cost is the loss of total reality.
A congruence bounds the labels even when a test uses two
independent coordinates. The remaining fibres are plane
sextics with three ordinary nodes at infinity. We also separate different number
fields by ramification and splitting at auxiliary primes.

\subsection{The fixed curve and a bound for the labels}

Let \(S\) be a finite set of finite places of a number field.
In extensions, allow denominators at all places over \(S\).
For a fixed prime \(\kappa>5\) consider
\[
                         C:\quad Z^3=T(T^4+\kappa^3).
\]
Its \(S\)-integral points in any number field \(B\) can be
listed effectively by the superelliptic bound of B\'erczes,
Evertse and Gy\H{o}ry~\cite[Theorem~2.1]{BEG}. The polynomial
on the right is separable of degree five. The smooth
completion has genus four by Riemann--Hurwitz, with total
ramification over the five zeros and infinity. Only finitely
many cubic extensions of \(B\) add an \(S\)-integral point
with \(T\notin B\). Indeed the forms
\[
                         T^i\,dT/Z^2,\qquad i=0,1,2,
\]
are regular, with orders \(6,3,0\) at infinity.
At finite points \(dT/Z^2\) is nonvanishing, also at a
branch point by differentiation. The three conjugates
of \(T\notin B\) are distinct, so the evaluation matrix
has nonzero Vandermonde determinant up to nonzero column
factors. By Riemann--Roch the conjugate divisor has
\(h^0=1\). Apply Lemma~\ref{lem:triples117f}.

The Shanks polynomial and its discriminant are
\[
 f_m(U)=U^3-mU^2-(m+3)U-1,\qquad
 \operatorname{disc} f_m=(m^2+3m+9)^2.
\]
For ordinary integer \(m\ge3000\), neither \(1\) nor
\(-1\) is a root. Its splitting field \(K_m\) is cyclic
cubic and totally real. These fields are pairwise
distinct by Shanks and the isomorphism classification
of Hoshi~\cite{Shanks118,Hoshi118}. For each entry we use two distinct primes \(c_1,c_2\),
the prime \(\kappa\) of its curve, a positive integer \(N\),
and a positive integer \(M\) divisible by all rational primes
below its allowed denominators. For \(c=c_1,c_2\) put
\begin{equation}\label{eq:pair119f}
\begin{aligned}
 G_{c,m}(X,Y)&=\prod_{f_m(\rho)=0}
       \big((X+Y\rho+N\rho^2)^2+cN^2\big),\\
 u_m&=1+N(m^3+t),\qquad h_m=G_{c,m}(u_m,0),\\
 d_m^0&=h_m(\kappa^3+N^{12}h_m^4),\\
 A_m&=NP\big(1+d_m^0(Mm)^3\big),\\
 X&=u_m+A_m x,\qquad Y=A_m\eta,\qquad H_c=G_{c,m}(X,Y),\\
 T_c&=N^3H_c,\qquad d_c=H_c(\kappa^3+N^{12}H_c^4).
\end{aligned}
\end{equation}
Here \(t\ge0\) and the auxiliary prime \(P\) are chosen
separately for each test. Symmetry gives integer polynomials.
Use either two coordinates \(x,\eta\) or just \(x\) with
\(\eta=0\). The test \(y^3=d_c\) gives
\((T,Z)=(T_c,Ny)\) on \(C\). Conversely an \(S\)-integral
lift of \(T\) gives \(S\)-integral \(y=Z/N\) by monicity.

The roots of \(f_m\) are real with distinct squares.
A pair of opposite roots would force the third to be
\(m\), whereas \(f_m(m)=-m^2-3m-1\ne0\). Thus at
\(\eta=0\) the six roots in \(x\) are distinct and nonreal.
Fix a first label \(m_0\ge3000\). We use only
\(m\equiv m_0\bmod P\). Choose \(t\) so that
\(h_{m_0}\) is a regular value of \(G_{c,m_0}\)
over \(\overline{\Q}\). This is effective. There are
only finitely many critical values since the function
is constant on each irreducible component of its critical
locus in characteristic zero, and \(G_{c,m_0}(u_{m_0},0)\)
grows with \(t\). Choose \(P>5\) outside \(MNc\kappa\)
such that
\begin{enumerate}
\item \(f_{m_0}\) is separable modulo \(P\) and
\(G_{c,m_0}=h_{m_0}\) is smooth in the affine plane
over \(\overline{\mathbb F}_P\),
\item \(d^0_{m_0}\) is a nonzero cube modulo \(P\).
\end{enumerate}
Only finitely many primes fail the first test, by clearing
denominators in a Nullstellensatz identity. For the second
one can take split primes in a splitting field of
\(Z^3-d^0_{m_0}\) by Chebotarev~\cite{Cheb51}.

\begin{lemma}\label{lem:trace119f}
Fix \(T\ne0\) in a number field \(B\). All allowed labels
\(m\ge3000\) for which \(T_c=T\) has an \(S\)-integral lift
in any finite extension of \(B\) lie in a computable finite
set. In \(B\) one can list all the lifts. Only finitely
many cubic extensions of \(B\) add any lifts.
\end{lemma}
\begin{proof}
Write \(h=T/N^3\), \(a_m=1+d_m^0(Mm)^3\). The integer
\(a_m\) is prime to the primes below \(S\) and
\(h\equiv h_m\bmod a_m\) in the extension ring of
\(S\)-integers. Choose \(D\in\Z_{>0}\) with \(Dh\)
integral. Then \(D(h-h_m)/a_m\) is integral at all
places, including those above \(S\), and belongs to
\(B\). For large \(m\) it is nonzero and has absolute
value less than one at every archimedean embedding.
Indeed \(h_m\ge u_m^6\) by reality of the roots, and
\(a_m\) grows at least as fast as \(m^3 h_m^5\).
This contradicts the norm bound, with an effective
threshold by comparison with the conjugates of \(h\).

For each remaining label admitting a lift one necessarily
has \(h\equiv h_m\bmod P\) at every place above \(P\).
On the curve \(G_{c,m}(X,Y)=h\) all six affine linear
factors are units outside a fixed finite set of places
in a splitting field for any \(S\)-integral point over
\(B\). Two factors for the same \(\rho\) differ by
\(2N\sqrt{-c}\). Inverting its prime divisors, the
effective unit equation~\cite[Theorem~1]{GY36} lists
both factors. Two distinct \(\rho\)'s determine \(X,Y\).
Filter by the substitutions, the equation, membership
in \(B\) and integrality.

The projective sextic has three ordinary nodes at infinity,
in both characteristic zero and the specified reduction.
Indeed in the chart \(Y=1\) the two factors through
\([-\rho:1:0]\) have distinct linear parts
\(X+\rho+(N\rho^2\pm N\sqrt{-c})W\) in homogeneous
coordinates \([X:Y:W]\). The other four factors are
units there. There are no affine singularities in
characteristic zero. One would reduce either to a
forbidden affine singularity or to one of those nodes.
In the latter chart the two first derivatives have
invertible Jacobian at the reduced node. Over a finite
local extension containing both points there is a unique
critical lift in that residue class, already supplied by
the node at infinity. This excludes an affine singularity.
The sextic is geometrically integral. It has no repeated
component and any two complementary groups of components
would have intersection number at least five, whereas
the three nodes contribute at most three.

The normalisation has genus \(10-3=7\). Write \(G_X\)
for the partial derivative in affine coordinates.
The differentials \(X^iY^j\,dY/G_X\), \(i+j\le2\),
are regular. On the smooth affine part use
\(dY/G_X=-dX/G_Y\). At each branch at infinity
\(1/Y\) is a uniformiser, \(X,Y\) have at most simple
poles and \(G_X\) has pole order four. Indeed the two
parallel factors differ by a nonzero constant, their
product has order four since the other four factors
have simple poles and \(h\ne0\), and precisely one
of the two has positive order. Differentiating that
factor gives the unique term of pole order four.
Thus the displayed forms separate any three distinct
affine points in the sense of independent evaluations,
using products of two affine lines. A new point in a
cubic extension has three distinct conjugates, with
\(h^0=1\) for their sum by Riemann--Roch.
Lemma~\ref{lem:triples117f}, allowing the fixed inverted
places, proves the last assertion.
\end{proof}

In the fields for this entry neither \(\sqrt{-c}\) nor
\(\sqrt{-\kappa}\) is present. Adjoining \(K_m\) has
degree one or three, so no factor of \(G_{c,m}\)
can vanish. Also \(T_c^4=-\kappa^3\) would imply
\((T_c^2/\kappa)^2=-\kappa\). Hence \(d_c\ne0\).
The effective point list on \(C\) and the lemma list
all successful labels and test solutions in each
fixed number field in use.

\subsection{Statement and construction}

\begin{theorem}\label{th:field119}
There is one computable Galois extension \(L/\Q\), with
group
\[
             \left(\prod_{\mathbb N} C_3\right)\rtimes C_2
\]
where \(C_2\) acts by inversion, having the following
properties. For every number field \(E\) put \(K=EL\). Let \(S\) be any
finite set of finite places of \(E\).
Put \(L_0=L\cap\mathbb R\) in our chosen embedding.
The field \(K\) has effective Northcott, and membership
in \(K\) and in \(\mathcal O_{K,S}\) is decidable.
For every \(r\ge3\) there is an effective integer polynomial
in \(j,e\) and \(r\) unknowns, depending on \(E,S,r\),
such that simultaneously for
\[
                   \mathcal O_{L_0}\subseteq R\subseteq\mathcal O_{K,S}
\]
its \(R\)-points at ordinary \(j,e\in\mathbb N\) partition
into nonempty finite sets indexed by the distinct outputs
of \(W_j(e)\). Given an output, its whole set of points
can be computed for \(R=\mathcal O_{K,S}\) and for any
such \(R\) with decidable membership.
In particular each computably enumerable subset of
\(\mathbb N\) has a representation with finite fibres.

The fibres are geometrically integral, smooth at every
\(R\)-point and have smooth real and \(p\)-adic points
with coordinates in \(\Z_p\) at every finite prime \(p\).
They have no ordinary integral point. The total degree
in the unknowns is \(90\cdot5^{\max(0,r-5)}\), in particular
\(90\) for each of three, four and five.
\end{theorem}

\begin{proof}
Enumerate the data \((E,S,r)\) in the statement by
\(n=0,1,\ldots\), adding one entry to the active list
at each stage. Include \((\Q,\varnothing,3)\).
\emph{Separating the parameter families.}
Put \(D(m)=m^2+3m+9\) and
\(\lambda=3\zeta_3\), so \(D(m)=(m-\lambda)(m-\bar\lambda)\).
For the \(i\)-th entry let \(N_i^*\) be the normal closure of
\(E_i F\) over \(\Q\). We choose positive integers \(M_i,H_i\)
and a prime \(p_i^*>5\) such that the labels
\begin{equation}\label{eq:family119}
                      m=M_i+H_i u^2,\qquad u\in\mathbb N,
\end{equation}
have the following properties.
\begin{enumerate}
\item \(p_i^*\) is unramified in \(N_i^*\),
ramified in every \(K_m\) of family \(i\) in the range
\(m\ge3000\), and unramified in all the other families.
\item For each cyclic cubic subfield of \(N_i^*\) over
\(\Q\) there is a prime inert in that subfield and
split completely in every \(K_m\) in family \(i\).
\end{enumerate}
These conditions separate different families even after
compositum with the current radical extension.

For the inductive choice keep the square classes
\[
     \delta_i=(\lambda-M_i)/H_i,\qquad
     \bar\delta_i=(\bar\lambda-M_i)/H_i
\]
jointly independent in \(F^\times/F^{\times2}\).
Given the earlier families, take \(p_i^*\) split in \(F\)
such that all the previous classes reduce to nonsquares
at a place above it. Chebotarev gives such primes in the
multiquadratic extension by simultaneous sign change.
One can apply it over \(F\) and keep only degree-one
primes. Avoid the preceding constants, their prime supports,
all earlier auxiliary primes of this construction and the
primes ramified in \(N_i^*\). Thus \(D(m)\) is a unit at
\(p_i^*\) for every earlier family, since its vanishing
would make one of those nonsquares a square.

For each cyclic cubic subfield of \(N_i^*\) choose a
different fresh prime greater than three inert in it.
Require \(m\equiv-3/2\) at these primes. This is a split
specialisation since \(f_{-3/2}(1)=0\) and \(D(-3/2)=27/4\)
is a unit there. At \(p_i^*\) require \(p_i^*\Vert D(m)\)
by prescribing a lift of one simple root modulo \((p_i^*)^2\).
At each earlier \(p_j^*\) require \(m\equiv0\), giving
a unit discriminant. Let \(H_i\) be a common multiple
of these moduli. At another fresh prime \(v_i>5\) split
in \(F\), avoiding \(H_i\) and every earlier square-class
support, impose \(v_i\Vert D(M_i)\). Take \(M_i\ge3000\)
by the Chinese remainder theorem satisfying this additional
requirement and all the requirements on \(m\).
At the two places over \(v_i\) the new pair of square
classes has valuation vectors \((1,0),(0,1)\) in some
order. This proves the induction.
Finally \(p_i^*\Vert D(m)\) forces ramification.
Locally \(f_m(Z+\zeta_3)\) is Eisenstein when
\(m\equiv3\zeta_3\), since \(f_m(\zeta_3)=m-3\zeta_3\)
and \(f_{3\zeta_3}(Z)=(Z-\zeta_3)^3\).
Use the conjugates in the other case. Unit discriminant
elsewhere at the prescribed primes gives unramifiedness.
This proves both assertions.

For entry \(i\) choose three distinct fresh primes
\(c_{1,i},c_{2,i},\kappa_i>5\) unramified in every
\(N_j^*\) with \(j\le i\), avoiding all earlier such
primes. Choose a prime \(\ell_i>100000\) distinct from
them and outside the rational support of its allowed
denominators. For this entry write
\[
  N:=\ell_i\kappa_i(100000!)^3,\qquad
  M:=\prod_{p\ \mathrm{below}\ S}p .
\]
The extra factor \(\kappa_i\) can be omitted when already
dividing \((100000!)^3\). Suppress \(i\) in \(N,M,c_1,c_2,
\kappa,\ell\) within the entry, and take a rational prime
\(b\) unramified in \(EF\). The square roots
\(\sqrt{-c_1},\sqrt{-c_2},\sqrt{-\kappa}\) are excluded
from \(EF\) by ramification and stay excluded under
the subsequent extensions of degree a power of three.

Choose \(t,P\) in each test as above with \(m_0=M_i\).
Call the two auxiliary primes \(P_{1,i},P_{2,i}\).
Replace \(H_i\) by \(H_i(P_{1,i}P_{2,i})^2\). This
restricts the family in \eqref{eq:family119} as required
without changing the square classes or the preceding
prime conditions.

For \(k\ge1\) put \(V_1(u_1)=u_1\) and recursively
\[
     V_k(u_1,\ldots,u_k)=u_1^5+b\,V_{k-1}(u_2,\ldots,u_k)^5.
\]
Put \(k=\max(1,r-4)\).
Use \(x=V_k\) in test \(c_1\), and \(x=v\) in test \(c_2\).
Use independent free coordinates \(\eta_1\) for \(r\ge4\)
and \(\eta_2\) for \(r\ge5\), setting each missing one to
zero. Thus the two tests together use \(r-1\) coordinates.
Combine the two tests in the monic polynomial
\begin{equation}\label{eq:combined119f}
 \prod_{\alpha^3=D_1,\,\beta^3=D_2}
                   (z-\alpha-\ell\beta)
 =\big(z^3-D_1-\ell^3 D_2\big)^3-27\ell^3D_1D_2z^3 .
\end{equation}
Here \(D_1,D_2\) denote the resulting polynomials \(d_{c_1},d_{c_2}\).
All nine sums are distinct at every
\(S\)-integral choice of the first coordinates in our
tower. At a place above \(\ell\) both cubics reduce to
\(y^3-\kappa^3\), so distinct first roots have distinct reductions
and the second roots are integral. After recovering the
first root the second follows. A root of the product in
\(K\) thus determines two roots in \(K\) by Galois
invariance. Both are \(S\)-integral by monicity.
We recover the two tests only in the upper ring
\(\mathcal O_{K,S}\). This also proves
smoothness at such solutions. At ordinary integral
coordinates the two recovered roots would be ordinary
integers. But \(H_c\) is then a positive integer, and if
\(y^3=H_c(\kappa^3+N^{12}H_c^4)\), the two factors
would be coprime since \(H_c\equiv1\bmod\kappa\).
Both would be cubes. Writing \(H_c=A^3\), the second
factor is \(\kappa^3+((NA)^4)^3\), strictly between
consecutive cubes since \(N\ge\kappa\).

\emph{Assignment and scheduling.}
Start with \(B=F\). At any stage \(B\) is obtained from \(F\)
by adjoining real cube roots of independent positive rational
numbers. Thus \(B/\Q\) is Galois, and its Galois group over
\(F\) is elementary abelian of exponent dividing three.
Complex conjugation acts by inversion, so the maximal
abelian subextension over \(\Q\) is \(F\).
When an entry is first assigned compute the lists
of both tests in \(\mathcal O_{EB,S}\). Choose a positive
integer \(h_n\) larger than all their successful labels.
The direct parameter for this entry is
\[
          m=M_n+H_n\big(h_n+(j+e)^2+j\big)^2.
\]
The labels are disjoint across entries by the private
ramification primes. Within each entry, taking a square
root and then the integer square root of \((j+e)^2+j\)
recovers \(j,e\) uniquely. No assigned label succeeds initially.

Dovetail the machines for all assigned entries, serving each
new distinct output for each entry and input exactly once
in a fair queue. At most one request is served per stage.
For a request of label \(m\) perform one extension step
for \(c=c_1\), then one for \(c=c_2\), with the same label.
At each step write \(c'\) for the opposite colour.
For every active entry separately list all its assigned
labels \(l\ne m\) already passing test \(c'\) over the
current \(\mathcal O_{EB,S}\). This is an effective finite
list by Lemma~\ref{lem:trace119f}. Recompute the lists
between the two steps.

\emph{Local choices for one step.}
For each active entry \(i\) and each listed \(l\)
choose a separate large rational prime \(q\) unramified
in all the active normal closures such that
\begin{gather*}
 q\text{ splits in } B K_m,\qquad
 q\text{ is inert in }K_l,\qquad
 E_i B\text{ has a degree-one place at }q.
\end{gather*}
If an entry's list is empty still choose one prime for it,
omitting the inertness condition. Denote the served entry
by \(j\) in this paragraph. The two tests are indexed by
\(d=1,2\), with \(d'\) the other index. For the served
index \(d\) impose
\[
 \left(\frac{-c_{d,j}}q\right)
   =\left(\frac{-c_{d,i}}q\right)=1,\qquad
 \left(\frac{-c_{d',i}}q\right)
   =\left(\frac{-\kappa_i}q\right)=-1.
\]
Avoid the primes of the served \(5bA_m\), all active
denominators and constants \(N\), the
discriminants of the specified Shanks polynomials, and
the discriminant and constant term of the served
polynomial \(H_c\) in \(x\) at \(\eta=0\). We make
all new prescribed solutions with \(\eta=0\).

First impose the conditions on the cubic fields. The
compositum of \(K_m,K_l\) has group \(C_3^2\), omitting
one \(C_3\) if appropriate. Its intersection with \(B\)
is trivial by abelianisation. We can therefore specify
the required automorphism on \(B K_m K_l\).
To extend this choice by the identity on \(E_i F\), write
\(J=B K_m K_l\), omitting \(K_l\) if
there is no listed label. The extension \(J/F\) is elementary abelian of exponent dividing three.
Consider the
characters to \(\mathbb F_3\) of \(J\cap E_i F\),
inflated to \(\operatorname{Gal}(J/F)\). They decompose
as a sum of a character of \(B/F\) and characters of
the two Shanks fields, by the disjointness already proved.
None can have a nonzero \(K_l\) component. Indeed add such
a character to its complex conjugate. This kills its
\(B\) component and doubles the other components. The
resulting nonzero character would cut out over \(F\)
the compositum with a cyclic cubic over \(\Q\) contained
in \(N_i^*\), where \(i\) is the entry of \(l\).
Both the original character field and its conjugate lie
in \(N_i^*\), which proves this containment.

If \(m\) belongs to a different family, that cubic ramifies
at \(p_i^*\) because of its nonzero \(K_l\) component
and the unramifiedness of \(K_m\). This contradicts the
choice of \(p_i^*\). In the same family the cubic is contained
in \(K_m K_l\) and would split at its designated inert
prime, again impossible. Thus the specified automorphism
fixes \(J\cap E_i F\), also when \(K_l\) is absent. It extends
by the identity on \(E_i F\).

The quadratic conditions are compatible as well.
The field \(J/F\) has odd degree. Over \(E_i F\)
the three square classes from entry \(i\) are independent,
by valuation at the three defining primes. If \(j>i\),
the served class from entry \(j\) has a further fresh
prime unramified in \(E_i F\). If \(j<i\), its defining
prime is earlier, so the three new valuations still give
independence modulo its class. Any class already trivial
there is required to have positive sign.
These relations persist over \(E_i J\) by odd degree. Thus the
automorphism fixing \(E_i F\) on \(E_i J\) extends with
the prescribed signs on the rational square roots.
Indeed the only possible extra relation when \(j<i\)
is triviality of the served class in \(E_i F\), on
which the automorphism is already the identity.
Chebotarev~\cite{Cheb51} in the normal closure gives
the primes with the specified Frobenius representative
at a suitable place. This fixes \(E_i B\), giving the
claimed residue degree there.

For the served entry, \(H_c|_{\eta=0}\) has a simple nonzero
root modulo \(q\). We can realise that root as
\(x=V_k(\mathbf u)\) modulo \(q\) with nonzero
differential. This is immediate for \(k=1\).
For \(k=2\) use \(u_1^5+b u_2^5\), and for \(k>2\)
set all but the first two coordinates to zero, giving
\(u_1^5+b u_2^{25}\). In both cases it suffices to write
the nonzero residue as \(U^{25}+b V^{25}\).
For \(q\) sufficiently large and prime to \(5b\)
the projective Fermat curve so obtained is smooth of
genus \(276\). The Hasse--Weil lower bound exceeds the
at most 25 points at infinity, and at least one variable
is nonzero. Hence the required lift exists. Prescribe
the coordinates modulo \(q^2\) with \(q\Vert H_c\).
When serving the second test use the free coordinate
\(v\) directly in place of \(x\).
At the protected entry's degree-one place, the opposite
test has \(H_{c'}\ne0\bmod q\) for \emph{every} label
and all \(x,\eta\) in the residue field. In fact each
root of the reduced Shanks polynomial has degree one
or three. A quadratic root would force a distinct linear
factor and a nonsquare discriminant, whereas the
discriminant is a square. Therefore the expression
\(X+Y\rho+N\rho^2\) cannot equal \(\pm N\sqrt{-c'}\)
since the latter has degree two. If \(l\) was specified,
the served index for the protected entry at \(l\) has
\(-c\) square there but \(\rho\) of degree three by
inertness and the unit discriminant. A quadratic in
\(\rho\) with nonzero leading coefficient \(N\) cannot
vanish. These exclusions are valid even for coordinates
which are new in a totally ramified extension.

\emph{Making and testing the extension.}
At step \(s\) choose a further arbitrarily large prime
\(p_s\) unramified in the compositum of \(B\) and the
normal closures of all active \(E\)'s. Take it outside
the previous moduli and the primes of \(5bA_m\),
split in the splitting field of
\(H_c|_{\eta=0}\) and avoiding its nonzero discriminant
and constant term. Impose \(p_s\Vert H_c\)
on the served coordinate, using the same lifting argument
as at the other primes and \(v\) for the second test.
Choose all the ordinary witness coordinates of this test
by the Chinese remainder theorem. Write \(x_*\) for
the resulting \(V_k(\mathbf u)\) or \(v\) and put
\[
               a:=d_c|_{x=x_*,\,\eta=0}>0,\qquad B':=B(\sqrt[3]a).
\]
Each chosen prime divides \(a\) exactly once.
The extension is cubic and totally ramified above
every such prime, also after adjoining any active \(E\).
The new radical is independent of the preceding ones
by the valuation at \(p_s\).

Each entry uses its own \(\kappa_i,S_i\) in the
following height and rejection tests.
Require \(p_s>2^{120s}\). For each active entry
compute all old \(S\)-integral points of \(C\) over
\(EB\). For each with \(T\ne0\), reject \(B'\) if
\(T_c=T\) in either test acquires any new \(S\)-integral
coordinate tuple over \(EB'\). This is a finite effective
test by Lemma~\ref{lem:trace119f}, which also shows that
only finitely many cubic extensions can fail it.
Here we test just \(x,\eta\), before decomposing \(x\)
via \(V_k\). When additionally \(Z\) is old, \(y=Z/N\)
is old as well.

Reject \(B'\) if some active entry gains an \(S\)-integral
point of \(C\) with \(T\notin EB\). For the additional
coordinates in \(V_k\) we also retain a finite list of
equations \(u^5+bv^5=t\), \(t\ne0\), for each entry,
initially empty. Reject if any such equation gains
an \(S\)-integral point. These tests are effective.
For the plane quintic split its five homogeneous linear
factors over a number field and invert the primes of all
constants, the nonzero value \(t\) and the pairwise
determinants. Each factor is a unit outside the enlarged
finite set. A linear relation among three gives the same
unit equation as before and hence the direction, leaving
at most five possible scalars. The projective quintic is
smooth of genus six. Its canonical forms are conics,
which impose independent evaluations at any three distinct
points. Thus Lemma~\ref{lem:triples117f} also applies
to the quintic.
After a rejection use a
larger \(p_s\) also unramified in every rejected field
at this step. The fields \(EB'\) then tried for any
one entry are distinct cubic extensions of \(EB\), by
ramification at the new prime. Only finitely many can
fail the fixed finite list of tests. Accept the first
successful choice and replace \(B\) by \(B'\).

To justify the exclusions, write \(B\) again for the old
field. Any new successful tuple for a test over \(EB'\)
lies over a new point of \(C\) with \(T\in EB\) and \(Z\)
generating \(EB'/EB\). At each designated degree-one
place for that entry the cubic \(Z^3=T(T^4+\kappa^3)\) must
give a ramified extension. Its right hand side is integral
there and must vanish modulo \(q\), since \(q>3\).
Here \(T\) need not occur as the projection of an old
point, so the preceding finite list alone would not
exclude this case. The factor \(T^4+\kappa^3\) cannot vanish since \(-\kappa\)
is a nonsquare. Thus \(T\equiv0\), and the residue field
above the place is still \(\mathbb F_q\). The local
exclusions show that test \(c'\) gains nothing and that
test \(c\) gains nothing at any listed label. The served
test does gain its prescribed integral solution with
\(x=x_*,\ \eta=0,\ y=\sqrt[3]a\).

For every newly acquired first-test tuple, including
new tuples at already successful assigned labels, compute all decompositions \(x=V_k(\mathbf u)\)
for its assigned arity. This uses a finite recursion of
the indicated quintics, retaining every nonzero right
hand side encountered, including those with no solution.
For right hand side zero only \((0,0)\) is possible,
since \(X^5+b\) is Eisenstein over \(EF\) at any place
above \(b\), and all further degrees divide powers of
three. The tests on the retained quintics now preserve
all old lists of decompositions. The prescribed first-test coordinate already
has an integral decomposition by construction.

Consequently only the served label can acquire new
simultaneous solutions, and over its two steps it acquires
a nonempty finite set of new solutions, including an
integral one. All these assertions first hold in the
upper ring, with actual lists of the new solutions.
The prescribed solution uses ordinary integers and
the real cube roots adjoined at the two steps.
Hence it lies in \(\mathcal O_{L_0}\). Intersecting
each upper-ring set with \(R^r\) therefore preserves
nonemptiness, and gives the asserted partition even
if \(R\) is not integrally closed. Given an output
we find its two steps by simulation.

Take \(L\) to be the union of the accepted \(B\)'s.
There are infinitely many steps. Independence and
complex conjugation give the claimed Galois group
in the inverse limit. Every point over the upper ring occurs
at a finite stage. After the assignment of \(E,S,r\)
the bound involving \(p_s\) reduces enumeration at
any fixed height to a computable finite field layer.
Indeed \eqref{eq:height116} gives
\(p_s\le 2^6 H(\alpha)^{12}\) for any new
\(\alpha\in EB'\setminus EB\) since the step is
cyclic cubic. This proves effective Northcott and the membership
assertions. For membership first list the elements up
to a bound for the given height and compare algebraic
numbers. In a finite layer, checking the finitely many
primes of the denominator ideal suffices for integrality
away from \(S\).
The same tower handles the integer rings of finite
extensions of \(L_0\). Indeed each such extension is
generated over \(L_0\) by finitely many algebraic
elements, so it lies in some \(EL\) and contains \(L_0\).
A program printing only once upon acceptance gives
the finite-fibre assertion.

\emph{Geometry and local points.}
Each cubic is irreducible over the corresponding rational
function field with algebraically closed constants. In
fact \(H_c\) at \(\eta=0\) has simple nonzero roots, so after the
substitution \(V_k\) it still has a simple factor,
as seen by setting all but the first variable to zero.
The second factor of \(d_c\) is \(\kappa^3\ne0\) there. This gives
Eisenstein for the cubic. The two variable sets are
disjoint, so the product of the covers is integral,
of generic degree nine over their joint base.
The nine sums are distinct generically by separation
at integral arguments. Hence \eqref{eq:combined119f}
is monic and absolutely irreducible. The degrees of
\(D_1,D_2\) are \(30\cdot5^{k-1},30\), respectively.
The leading terms with equal degrees cannot cancel,
as they use disjoint variables. The degree follows
from the explicit formula.

At real places take the first coordinates zero and
real cube roots. At each finite prime perform the following
procedure separately for the two tests, always setting
\(\eta=0\). At primes dividing \(A_m\) take \(x=0\).
If \(p\mid N\) and \(p\ne\kappa\), then
\(d_c\equiv\kappa^3\bmod N\), so we have roots by Hensel's
lemma, including at three since \(27\mid N\).
For \(p=\kappa\), the quotient \(d_c/\kappa^3\) is one
modulo \(\kappa\). At \(p=P\) use the nonzero cube
\(d^0_{m_0}\bmod P\). At all remaining prime divisors
of \(A_m\) we have \(d_c=d_m^0\equiv-(Mm)^{-3}\bmod p\).
These nonzero cubes lift as well.
At any other prime \(p>100000\) specialise \(x=w^5\),
available by setting the later coordinates of \(V_k\)
to zero and, when \(k=1\), choosing the first coordinate
itself as \(w^5\).
Over \(\overline{\mathbb F}_p\)
the polynomial \(d_c|_{x=w^5,\eta=0}\) has degree \(150\) and
is not a cube. Indeed the four factors \(H_c|_{x=w^5,\eta=0}-u\)
for the distinct roots \(u\) of \(\kappa^3+N^{12}u^4\)
are pairwise coprime and coprime to \(H_c\).
If the product defining \(d_c\) were a cube, each
factor would be a cube. Two nonconstant polynomial
cubes cannot differ by a nonzero constant, by factoring
their difference. The smooth model of the cubic cover
therefore has genus at most \(148\) by Riemann--Hurwitz.
There are at most \(150\) points above zeros of the
polynomial counted with their multiplicities as a bound,
and at most three over infinity. Indeed a zero of
multiplicity \(h\) has \(\gcd(3,h)\le h\) points above it.
Since \(p+1-296\sqrt p>153\), Hasse--Weil gives a
finite argument with a nonzero cube value. Lift the
first coordinates to ordinary integers and then lift
the two cube roots. In all cases separation of the
nine sums holds at those ordinary first coordinates
in characteristic zero, giving smooth local points.
\end{proof}

\begin{example}
The two tests can be checked modulo auxiliary
primes without performing the global scheduling. Take
\(\ell=100003\), \(N=\ell(100000!)^3\), \(\kappa=7\),
\(M=1\), \(t=0\), \(m=3000\), \(l=3001\).
For this local illustration alone use \(c=2,5\) and
\(P=1\) in the scale. Fix \(\eta=0\). The following
residues use \(x=w^5\).
\[
\begin{array}{c|r|r|r|r|r}
 c&q&N\bmod q&w&w^5\bmod q&d_c\bmod q^2\\ \hline
 2&101419&30319&20838&10197&10046971816\\
 5&105727&13158&53208&6107&4104956502
\end{array}
\]
At both primes \(f_m\) splits and \(f_l\) is irreducible.
Both final residues are nonzero multiples of \(q\).
The first radicand is a nonzero cube modulo the second
prime. This computation tests the local choices only.
The actual construction uses the auxiliary primes \(P\)
and fresh \(c>5\).
\end{example}

The tower contains \(\sqrt{-3}\), and \(L_0\) is its real
subfield in the specified embedding. Every finite extension
of \(L\) has the form \(EL\) for a number field \(E\).
The coefficients depend on the entry, fixed before \(j,e\).
This construction leaves open the corresponding questions
for ordinary integers and for any fixed finite number field.
We now restrict all but the last coordinate.

\section{The degree of the last coordinate}

We prove a more precise form of the assertion in
the introduction. The degree is forced at all solutions
with the first coordinates in the ground ring. It does
not have to be imposed to discard unwanted solutions.

\begin{theorem}\label{cor:one119}
Use Theorem~\ref{th:field119} with \(K=EL\) and any
\(r\ge3\). Restrict the first \(r-1\) coordinates to
\(\mathcal O_{E,S}\), and allow \(z\in\mathcal O_{K,S}\).
Every solution has
\[
 [E(z):E]=9 .
\]
For fixed first coordinates there are either no such
last coordinates or exactly nine of them.
If the first coordinates are ordinary integers, the
nine roots, when present, are algebraic integers of
absolute degree nine. Precisely one of the roots is real.
When \(E=\Q\) it is in \(\mathcal O_{L_0}\).

Every output still contributes a nonempty finite set
when the first \(r-1\) coordinates are restricted to
\(\Z\) and the last to \(\mathcal D_9\). In particular
for \(r=3,4,5\) the finite-fold representations in the
introduction have degree ninety in the unknowns.
\end{theorem}
\begin{proof}
Let \(F=\Q(\zeta_3)\) and hold the first coordinates
fixed. The separation at \(\ell\) in
\eqref{eq:combined119f} recovers a unique pair
\(\alpha_1,\alpha_2\in\mathcal O_{K,S}\) with
\[
 \alpha_i^3=D_i\in E^\times,\qquad
 z=\alpha_1+\ell\alpha_2 .
\]
Here the individual \(D_i\) are in \(E\) because all
coordinates preceding \(z\) are in \(E\).
Consider the finite layers \(EB\) of the construction
from the moment the entry \((E,S,r)\) is assigned.
At assignment neither test succeeds at this label.
Each radical first belongs to one later layer. Since
the layers contain \(\zeta_3\), entering the layer is
independent of the choice of cube root. The first
occurrences are distinct. Indeed an accepted step
can add test solutions for only one of the two indices
at each active entry, by the degree-one residue place
for that entry. The other index is excluded at every
label. The fixed first coordinates were available
already at assignment.

Consequently \(EF(\alpha_i)/EF\) are nontrivial cyclic
cubic extensions. If they were equal the radicals would
enter at the same layer. Thus they are linearly disjoint
over \(EF\). The nine automorphisms of their compositum
send \(z\) to nine distinct sums by the same separation.
It follows that
\[
     9=[EF(z):EF]\le[E(z):E]\le9 ,
\]
the last bound following from monicity and degree in \(z\).
All nine sums belong to \(\mathcal O_{K,S}\).

For ordinary first coordinates \(D_i\) are positive
integers. The degree-nine equation is monic over \(\Z\),
so \([\Q(z):\Q]=9\) as well. Complex conjugation acts
on the pairs of roots. Since the sums are distinct it
fixes a sum exactly when it fixes both roots. Each cubic
has one real root. For \(E=\Q\), all
nine sums lie in \(L\), so the unique real one belongs
to \(\mathcal O_{L_0}\).

Finally, for any entry the prescribed solutions use
ordinary integers in the first \(r-1\) positions and
two real radicals explicitly adjoined to \(L\).
The prescribed sum belongs to \(\mathcal O_{L_0}\)
and has degree nine by what we have proved. Intersect
the disjoint finite groups of solutions attached to the
outputs with \(\Z^{r-1}\times\mathcal D_9\).
Every group survives and no new solution is introduced.
A program printing a single value if it accepts, and
nothing otherwise, proves the assertion about finite
fibres. Decidability of \(\mathcal D_9\) follows from
effective membership in \(L\), algebraic integrality,
the real embedding test and the degree test.
\end{proof}

\begin{corollary}
For every fixed \(r\ge3\), solubility on
\(\Z^{r-1}\times\mathcal O_{L_0}\) and on
\(\Z^{r-1}\times\mathcal D_9\) is computably enumerable
complete under many-one reductions. For the displayed
representing polynomials, restricting the last
coordinate to elements of degree at most eight in
\(\mathcal O_{L_0}\) leaves every input without solutions.
\end{corollary}
\begin{proof}
Use the preceding theorem with \(E=\Q\), \(S=\varnothing\)
and a fixed program recognising a complete computably
enumerable set. The input can be substituted effectively,
and enumeration of the two decidable domains gives the
upper bound. The degree statement follows for this
particular family. It gives no lower bound for other
representations.
\end{proof}

The additional domain cannot be replaced here by all
real algebraic integers of degree at most nine. Indeed
at \emph{any} tuple of ordinary first coordinates the
sum of the two positive real cube roots, with the
indicated weight, is an algebraic integer of degree
at most nine. Membership in the fixed field is essential.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{ABP} P. Alvanos, Yu. Bilu and D. Poulakis.
\href{https://arxiv.org/abs/0907.2097}{Characterizing algebraic curves with infinitely many integral points}.
arXiv:0907.2097, 2009. See \S1 for Siegel's theorem.
\bibitem{Faltings101} G. Faltings.
\href{https://doi.org/10.1016/B978-0-12-197270-7.50012-7}{The general case of S. Lang's conjecture}.
In \emph{Barsotti Symposium in Algebraic Geometry},
Perspect. Math. \textbf{15}, Academic Press, 1994, 175--182.
\bibitem{Sh103} A. Shlapentokh.
\href{https://doi.org/10.1016/j.jalgebra.2006.11.007}{Diophantine definability and decidability in extensions of degree 2 of totally real fields}.
\emph{J. Algebra} \textbf{313} (2007), 846--896.
\bibitem{Ganz103} D. Ganz.
\href{https://hexagonmath.org/pdf/2612.00860v1}{The decidability frontier of Diophantine problems}.
Preprint, Hexagon 2612.00860v1 (2026), Theorem~5.2(3) and Proposition~5.13(2).
\bibitem{GY36} K. Gy\H ory and K. Yu.
\href{https://doi.org/10.4064/aa123-1-2}{Bounds for the solutions of \(S\)-unit equations and decomposable form equations}.
\emph{Acta Arith.} \textbf{123} (2006), 9--41.
\bibitem{Cheb51} J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{Algebraic Number Theory}.
Chapters 7--8, inertia groups and the Chebotarev density theorem.
\bibitem{Shanks118} D. Shanks.
The simplest cubic fields.
\emph{Math. Comp.} \textbf{28} (1974), 1137--1152.
\href{https://doi.org/10.1090/S0025-5718-1974-0352049-8}{doi:10.1090/S0025-5718-1974-0352049-8}.
\bibitem{Hoshi118} A. Hoshi.
On correspondence between solutions of a family of cubic Thue
equations and isomorphism classes of the simplest cubic fields.
\emph{J. Number Theory} \textbf{131} (2011), 2135--2150.
\href{https://doi.org/10.1016/j.jnt.2011.05.001}{doi:10.1016/j.jnt.2011.05.001}.
\bibitem{BEG} A. B\'erczes, J.-H. Evertse and K. Gy\H{o}ry.
\href{https://doi.org/10.5486/PMD.2013.5748}{Effective results for hyper- and superelliptic equations over number fields}.
\emph{Publ. Math. Debrecen} \textbf{82} (2013), 727--756, Theorems 2.1 and 2.2.
\bibitem{Comp119} T. Zhu.
\emph{Few variables over the integers and their extensions}.
Research manuscript, version 119, included with this supplement.
\end{thebibliography}
\endgroup
\end{document}